\documentclass{article}

\usepackage{fullpage}
\usepackage{amsmath,amsfonts,amssymb,amsthm,enumitem,float,tikz,microtype}
\usepackage[hidelinks]{hyperref}
\usepackage{cleveref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\providecommand{\st}{{*}}
\newcommand{\Q}{\{0,1\}}
\newcommand{\scp}{\mathcal F}
\newcommand{\scq}{\mathcal G}
\newcommand{\ind}{\mathbf 1}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\Span}{span}
\newcommand{\V}{\mathcal V}
\newcommand{\cword}[1]{\texttt{#1}}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\Pr}
\title{More on the minimum and maximum size\\ of irreducible subcube partitions}
\author{\normalsize{Communicated by} \\ Yuval Filmus}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
We describe all tight irreducible subcube partitions of $\Q^n$ of minimum size. We also construct irreducible subcube partitions with $(2/3-O(1/\sqrt n))2^n$ parts, and show that the error term is best possible for this construction if we allow parts to be merged in an arbitrary order.
\end{abstract}

\paragraph{AI statement} The results were obtained using ChatGPT~6--6.3. See \Cref{sec:AI} for more details.

\section{Introduction}

In~\cite[Sections~2 and~3.3]{main} we mentioned three results without proof. The goal of this paper is to give the proofs. We also give an alternative proof of the lower bound on the size of a tight irreducible subcube partition.

A \emph{subcube partition} is a partition of $\Q^n$ into subcubes. We represent a subcube by a word in $\{0,1,\st\}^n$, where $\st$ signifies a free coordinate. A subcube partition is \emph{tight} if every coordinate is fixed by some part. It is \emph{irreducible} if no proper subset of it containing at least two parts has a subcube as its union. We call parts of dimension $0,1,2,3$ \emph{points, edges, squares, cubes}, respectively.

\subsection{Minimum size}

Filmus et al.~\cite[Theorem~20]{filmus} constructed tight irreducible subcube partitions of $\Q^n$ of size $2n-1$ for all $n\ge3$, and conjectured that this is the minimum possible size~\cite[Conjecture~14]{filmus}. In~\cite[Theorem~1.1]{main} we proved their conjecture. Here we go one step further and describe all examples attaining the bound. The proof of the characterization includes a proof of the lower bound. In \Cref{app:covariance} we give a different proof of the lower bound, using covariances with respect to a biased product distribution.

The idea is to take a subcube partition in dimension $n$ and make two copies of it. In one of the copies, replace several parts by two other parts covering the same set of vertices. Finally, merge corresponding parts which are identical in both copies.

\begin{theorem}\label{thm:classification}
Up to permuting and flipping coordinates, the only tight irreducible subcube partition of $\Q^3$ is
\begin{equation*}
 \mathcal S_3=\{000,01\st,\st01,1\st0,111\}\,.
\end{equation*}
Let $n\ge3$. A subcube partition $\scp$ of $\Q^{n+1}$ is tight and irreducible and has size $2n+1$ if and only if, up to permuting and flipping coordinates, it is of the form
\begin{equation*}
 \scp=\{\st P:P\in\scq\setminus\scq'\}\cup\{0P:P\in\scq'\}\cup\{1P_1,1P_2\}\,,
\end{equation*}
where $\scq$ is a tight irreducible subcube partition of $\Q^n$ of size $2n-1$, $\scq'\subsetneq\scq$ contains at least two parts, and $\bigcup\scq'$ is the disjoint union of two subcubes $P_1,P_2\notin\scq'$.
\end{theorem}

For example, in $\mathcal S_3$ we can replace $\st01,111$ by $001,1\st1$. This gives the following tight irreducible subcube partition of $\Q^4$ of size~$7$.
\begin{equation*}
 \st000,\ \st01\st,\ \st1\st0,\ 0\st01,\ 0111,\ 1001,\ 11\st1\,.
\end{equation*}

\subsection{Maximum size}

Denote the maximum size of an irreducible subcube partition of $\Q^n$ by $M(n)$. For $n\ge3$, Filmus et al.~\cite[Theorem~39]{filmus} obtained an upper bound on $M(n)$ using a lower bound of Forcade~\cite{forcade} on the size of a maximal matching in the hypercube. Combining their bound with the construction in~\cite[proof of Theorem~3.2]{main}, we obtain
\begin{equation*}
 \left(\frac23-O\left(\frac1{n^{1/3}}\right)\right)2^n\le M(n)\le\frac{2n-1}{3n-1}2^n\,.
\end{equation*}
We improve the lower bound.

\begin{theorem}\label{thm:maximum-size}
There are irreducible subcube partitions of $\Q^n$ with at least $(2/3-O(1/\sqrt n))2^n$ parts.
\end{theorem}

Both constructions start with a matching between vertices at levels $3r+1$ and $3r+2$ for each $r$. We take the edges of the matching and make all remaining vertices into points. As long as the resulting subcube partition is reducible, we merge two or more parts whose union is a proper subcube. The proof of \Cref{thm:maximum-size} works no matter how we choose which parts to merge. Can we improve the bound further by choosing a better matching?

\begin{theorem}\label{thm:barrier}
Let $n$ be sufficiently large, and let $C_1$ be a subcube partition of $\Q^n$ consisting of points and edges, in which every vertex whose Hamming weight is divisible by~$3$ forms a point. There is a sequence of merges starting at $C_1$ and ending at an irreducible subcube partition $C_2$ with at most $(2/3-\Omega(1/\sqrt n))2^n$ parts.
\end{theorem}

Thus in order to improve the error term using this approach, we would have to be more careful about the order in which we merge parts. We do not know whether the correct error term is of order $1/n$, as suggested by the upper bound, of order $1/\sqrt n$, or somewhere in between.

\section{Minimum size}\label{sec:min}

In this section we prove \Cref{thm:classification}. Let $\scp$ be a tight irreducible subcube partition of $\Q^n$, where $n\ge 3$, and let $m=|\scp|$. We call $\scp$ \emph{extremal} if $m=2n-1$.

\paragraph{Proof idea}
Suppose that we have obtained $\scp$ by applying the construction in \Cref{thm:classification}. How can we recover the last step? There is some coordinate $i$ such that exactly two parts fix $i$ to~$1$ (say). Moreover, if we throw away these two parts and erase coordinate $i$ from all remaining parts, we get an extremal subcube partition of $\Q^{n-1}$.

One difficulty is that even if we find a coordinate fixed to~$1$ by exactly two parts, the resulting subcube partition could be reducible. We will show that for our choice of $i$, in this case exactly two parts fix $i$ to~$0$ as well, and throwing away \emph{these} two parts works. This is the last step of the proof, which appears in \Cref{rec:section}.

How do we find $i$ in the first place? We associate with $\scp$ a graph on the coordinates. Roughly speaking, we would like to choose a coordinate fixed by as few parts as possible. We also need some connectivity properties of the graph, and so we will minimize over a carefully chosen subset of the coordinates. In order to show that this works, we need to understand when equality holds in the proof of the lower bound $m\ge 2n-1$.

\subsection{Two partitions of the same set}\label{lb:activities}
An $i$-edge joins points differing only at $i$. Its \emph{base} is their common assignment off $i$. The \emph{activity} $A_i\subseteq\Q^{[n]\setminus\{i\}}$ consists of the bases of the $i$-edges whose ends lie in different parts. At both ends of such an edge the part fixes $i$. On any other $i$-edge the part leaves $i$ free. Projecting the parts fixing $i=0$ off $i$ therefore gives a tiling of $A_i$, as does projecting the parts fixing $i=1$. The parts free on $i$ tile the complement after projection.

For example, take the five-part partition
\begin{equation*}
              \mathcal S_3=\{000,01\st,\st01,1\st0,111\}\,.
\end{equation*}
On coordinates $2,3$ the activity $A_1$ consists of $00,10,11$. Its two tilings are $00,1*$ and $*0,11$, as shown in \Cref{fig:base}.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=1.16cm,y=.57cm,every node/.style={font=\small},line width=.55pt]
\foreach \offset/\bit in {0/0,3.25/1}{
 \pgftransformshift{\pgfpointxy{\offset}{0}}
 \node at (1,2.99) {$x_1=\bit$};
 \node at (.5,2.34) {$0$};\node at (1.5,2.34) {$1$};
 \node at (-.26,1.5) {$0$};\node at (-.26,.5) {$1$};
 \fill[black!12] (1,1) rectangle (2,2);
 \draw (0,0) rectangle (2,2);
}
\draw (0,1)--(2,1) (1,1)--(1,2);
\draw (4.25,0)--(4.25,2) (4.25,1)--(5.25,1);
\node at (.5,1.5) {\cword{000}};\node at (1.5,1.5) {\cword{*01}};\node at (1,.5) {\cword{01*}};
\node at (3.75,1) {\cword{1*0}};\node at (4.75,1.5) {\cword{*01}};\node at (4.75,.5) {\cword{111}};
\end{tikzpicture}
\caption{The two $x_1$-facets of $\mathcal S_3$, with $x_2$ indexing rows and $x_3$ columns. The two shaded corners belong to one part extending across both facets. The other three corners form the activity of $x_1$ and are tiled differently on the two sides.}
\label{fig:base}
\end{figure}

Tightness makes $A_i$ nonempty. If $A_i$ were a proper subcube, its cylinder in direction $i$ would be a proper cubical union of parts from both sides. If $A_i$ were the whole cube, each $i$-facet would have to be a single part, contradicting tightness in the other coordinates. Thus every activity is noncubical.

We call the parts in either of the two partitions of $A_i$ \emph{tiles}. These partitions have no tile in common, since otherwise we could merge the corresponding two parts of $\scp$. Similarly, no two or more tiles on the same side have a subcube as their union.

\subsection{Factors and ranks}\label{sec:factors}
The proof in~\cite[Lemma~2.1]{main} orders the coordinates so that for each coordinate $i$ other than the first and the last, $A_i$ doesn't factor as a Cartesian product on the preceding and following coordinates. What if $A_i$ itself is a product of several sets which are not subcubes? We will see that in this case we can improve the lower bound.

\paragraph{Scopes}
A coordinate of $A_i$ is prescribed if it takes only one value, and free if flipping it never changes membership in $A_i$. Together these coordinates give the \emph{maximal subcube factor} of $A_i$. Indeed, the prescribed bits can be recorded and dropped, and the free bits can be varied independently. Any subcube that is a Cartesian factor can use only coordinates of these two kinds. The remaining coordinates carry the rest of the activity.

A set is \emph{indecomposable} if it does not split as a Cartesian product across any partition of its coordinates into two nonempty sets. Factor the remainder of each $A_i$ on disjoint coordinate sets until every factor is indecomposable. Write $\mathcal B_i$ for the resulting sets of coordinates. Each $B\in\mathcal B_i$ has at least two coordinates, since every one-coordinate factor belongs to the maximal subcube factor. The factor on $B$ depends on each of its coordinates and allows both values there. Since $A_i$ is noncubical, $\mathcal B_i$ is nonempty.
We call each $B\in\mathcal B_i$ a \emph{scope} of $i$. We keep track of its center $i$, writing $(i,B)$ for the scope and $D(i,B)=\{i\}\cup B$ for its support.

These coordinate sets are intrinsic. Indeed, in any other factorization, projection onto a given indecomposable factor expresses it as a product over the nonempty intersections with the other coordinate sets. Only one such intersection is possible. Applying this in both directions proves uniqueness. In \Cref{fig:base}, the only scope of $1$ is $\{2,3\}$.

\paragraph{Projection ranks}
For $S\subseteq[n]$, project each part $T$ onto $S$ and take the indicator of the resulting subcube. Write
\begin{equation*}
       \V(S)=\Span_{\mathbb R}\{\ind_{T|_S}:T\in\scp\},
       \qquad r(S)=\dim\V(S)\,.
\end{equation*}
We have $r(\varnothing)=1$ and $r([n])=m$, since the original parts are nonempty and disjoint. We will bound $m$ by adding the rank gains as we read the coordinates in order.

Fixing bits outside $S$ in a function in $\V([n])$ gives a function in $\V(S)$, since each part indicator restricts to zero or to the corresponding projected indicator. In particular $1\in\V(S)$, since the original indicators sum to $1$.

\paragraph{The gain at a coordinate.}
Let $P$ be the coordinates preceding $i$ and $C$ those following it. Write functions on $P\cup\{i\}$ as pairs, giving their values on the two $i$-sides. To measure the rank lost when averaging out $i$, we compare the kernel of averaging with the columns of the activity matrix. Put
\begin{equation*}
     K_i(P)=\{f:(f,-f)\in\V(P\cup\{i\})\},\qquad
     M_i(P)=\bigl(\ind_{A_i}(x,y)\bigr)_{x\in\Q^P,\ y\in\Q^C}\,.
\end{equation*}

The order \emph{splits} a scope $B\in\mathcal B_i$ if $B$ meets both $P$ and $C$. Let $s_i$ count these scopes.

\begin{lemma}[Rank gain]\label{rank-gain}
Every column of $M_i(P)$ belongs to $K_i(P)$, and
\begin{equation}\label{activity-gain}
   r(P\cup\{i\})-r(P)=\dim K_i(P)\ge\rank M_i(P)\ge 2^{s_i}\,.
\end{equation}
\end{lemma}
\begin{proof}
Averaging the two entries of a pair maps $\V(P\cup\{i\})$ onto $\V(P)$. Each projected indicator maps to the corresponding indicator on $P$ multiplied by $1$ or $1/2$ according as the part leaves $i$ free or fixes it. The kernel of averaging consists of the pairs $(f,-f)$ with $f\in K_i(P)$, giving the equality by rank--nullity.

Sum the indicators of the parts fixing $i=0$ and subtract the sum for $i=1$. Since both sides tile $A_i$, the resulting function in $\V([n])$ is $(\ind_{A_i},-\ind_{A_i})$. Fixing the $C$-bits to $y$ puts the corresponding column of $M_i(P)$ in $K_i(P)$.

The Cartesian factors of $A_i$ give a Kronecker product of their indicator matrices across the cut $P,C$, up to row and column permutations. Ranks multiply under this product, as one sees by reducing each matrix to an identity block and zeros. Every factor is nonempty. On a split scope its matrix has rank at least two, since the support of a rank-one matrix is a Cartesian product, contrary to indecomposability.
\end{proof}

Summing~\eqref{activity-gain} gives
\begin{equation}\label{order-cost}
         m\ge 1+\sum_i2^{s_i}=n+1+\sum_i(2^{s_i}-1)\ge n+1+\sum_i s_i\,.
\end{equation}
It therefore suffices to split $n-2$ scopes in one order.

\begin{theorem}\label{lb:main}
There is an order of the coordinates splitting at least $n-2$ scopes. It can be chosen to split every scope of any one prescribed coordinate. In particular $m\ge 2n-1$. More precisely, with $b=\max_i|\mathcal B_i|$ we have
\begin{equation}\label{lb:chain}
             m\ge 2n-1+(2^b-1-b)\,.
\end{equation}
\end{theorem}
\begin{proof}
By \Cref{selection,split-order} in \Cref{app:ordering} we can split $n-2$ scopes, including all the scopes of any prescribed coordinate. Choose a coordinate with $b$ scopes. In~\eqref{order-cost} it contributes $2^b-1$ beyond $n+1$, and the other coordinates contribute at least $n-2-b$.
\end{proof}

In particular, if $\scp$ is extremal then $b=1$. In other words, each $A_i$ is the product of a subcube and a single indecomposable factor on at least two coordinates.

\subsection{Reversing the construction}\label{examples}

Before using this information, let us dispose of the easy parts of \Cref{thm:classification}. A \emph{facet} is a subcube obtained by fixing a single coordinate. Restricting to the facet $i=b$ amounts to throwing away all parts fixing $i$ to $1-b$ and deleting coordinate $i$ from the remaining parts. We call a proper subcube which is a union of two or more parts a \emph{merger}.

\paragraph{The starting partition.}
In dimension three the unique tight irreducible subcube partition up to symmetry is $\mathcal S_3$ from \Cref{fig:base}. Indeed, no part can be a facet, since the opposite facet would have to be a single part. Thus all parts are edges and points. By \Cref{lb:main} there are at least five parts, and so there is at least one point. Since each edge contains one vertex of each parity, there are equally many points of each parity. Two points of opposite parity cannot be adjacent, and so must be antipodal. Hence there is exactly one point of each parity, leaving three edges. The six vertices other than the points form a six-cycle whose two perfect matchings are equivalent by symmetry. Conversely, $\mathcal S_3$ is tight. Its antipodal points cannot form an edge, and each pair of opposite facets is crossed by an edge part. Thus it is irreducible.

\paragraph{The extension.}\label{rec:extension}
In a tight irreducible partition $\scq$, choose a proper subfamily of at least two parts whose union $D$ admits a different tiling by two subcubes. Add a coordinate $i$. On $D$ keep the old tiling at $i=0$ and use the two new subcubes at $i=1$. Extend all other parts freely across $i$. We call this an \emph{extension}.

Call a facet \emph{valid} if restricting to it deletes exactly two parts and leaves a tight irreducible partition. For a fixed coordinate $i$ we call the parts free on $i$ \emph{common}. After restriction, the cells are the projections of common parts and the tiles of one tiling of $A_i$. We call the latter cells \emph{special}.

\begin{lemma}\label{extension}
An extension preserves tightness and irreducibility and takes extremal partitions to extremal partitions. In a tight irreducible partition of dimension at least three, a facet restriction deleting exactly two parts preserves tightness. If the restriction is also irreducible, it reverses an extension.
\end{lemma}
\begin{proof}
The extension adds one coordinate and two parts. It preserves tightness since the old facet is $\scq$ and the added bit is fixed on $D$. The set $D$ is noncubical by irreducibility of $\scq$. Neither new tile can be an old tile, since the other would then be a proper subcube tiled by old parts, hence a single old part too.

A merger fixing $i=0$ would give a merger in $\scq$ inside $D$. A merger fixing $i=1$ would have to project to $D$, which is not a subcube. If a merger leaves $i$ free, its old slice must be a single part of $\scq$ by irreducibility. An old part outside $D$ already extends freely. One inside $D$ would have to equal a new tile or $D$. All cases are impossible.

Conversely, suppose restriction deletes two parts. Their two tiles cover $A_i$, which is noncubical by \Cref{lb:activities}. If a coordinate $j\ne i$ is lost, all common cells and retained tiles leave $j$ free. Thus $A_i$ is free on $j$, but one discarded tile fixes $j$. Flipping $j$ anywhere in this tile must take us into the other tile. The other tile therefore fixes the opposite bit, and the same argument in reverse makes the tiles exact flips of each other. Their union would be a subcube.

If the restriction is irreducible, we may take it as $\scq$. Since $A_i$ is noncubical, its retained tiling has at least two tiles and is a proper subfamily. It differs from the discarded tiling since a shared tile would give a merger across $i$.
\end{proof}

\paragraph{What remains to be shown}
We must find a valid facet whenever $n\ge4$. From now on we assume that $\scp$ is extremal. \Cref{sec:cut} chooses the coordinate, \Cref{sec:force} finds two tiles on one side, and \Cref{rec:section} chooses which facet to retain.

\subsection{The equality graph}\label{eqgraph}
We first identify the scopes directly from the words of an extremal partition. Write $\mathcal T(X)$ for the parts fixing at least one coordinate of $X$, abbreviating $\mathcal T(\{i\})$ to $\mathcal T(i)$. Write $j\prec i$ for distinct coordinates if every part fixing $j$ prescribes the same bit of $i$. Say that $i,j$ are \emph{exclusive} if no part fixes both.

Join $i,j$ in a graph $G$ on $[n]$ if some part fixes both and neither $j\prec i$ nor $i\prec j$ holds. Write $N(i)$ for the neighbor set of $i$. We say that a graph is \emph{2-connected} if it has at least three vertices and remains connected on deleting any one vertex.

\begin{theorem}\label{lb:equality}\label{input}
For an extremal partition with $n\ge3$, the graph $G$ is 2-connected and the unique scope of $i$ is $N(i)$. Thus $A_i$ is the product of an indecomposable set $B_i$ on $N(i)$ and a subcube on the remaining coordinates off $i$.
\end{theorem}
\begin{proof}
By~\eqref{lb:chain} every coordinate has a single scope, say $S_i$. Fix distinct coordinates $s,i$ and take the $n-2$ scopes centered outside $\{s,i\}$. These scopes are sparse in the sense of \Cref{app:ordering}, that is, each set of $k\ge2$ coordinates contains at most $k-2$ of their supports. Indeed, if $X$ violates~\eqref{sparse}, then $X$ is proper and all but at most one of its coordinates have their scope inside $X$. Setting aside that possible exception contradicts \Cref{lb:connect}. By \Cref{split-order} we can split all the selected scopes. Their centers are interior to the order, so by reversal we can order from $s$ to $i$.

The rank starts at $1$. The two endpoints contribute at least one each in~\eqref{activity-gain}, and the $n-2$ interior coordinates contribute at least two each. This accounts for all $2n-1$ dimensions, so equality holds at every step. In particular $\dim K_i([n]\setminus\{i\})=1$.

Consider the bipartite graph whose two sides are the two tilings of $A_i$, connecting two tiles if they intersect. We claim that this graph is connected. In each component the tiles on either side cover the same set $D$. Subtracting the two sums of part indicators puts $\ind_D$ in $K_i([n]\setminus\{i\})$. Distinct components would give nonzero indicators with disjoint supports. This argument applies to every $i$.

If $j\notin S_i$ and $j\ne i$, then $A_i$ prescribes $j$ or is free on $j$. In the first case $i\prec j$. In the second, two intersecting tiles of the opposite tilings of $A_j$ have the same $i$-symbol. Indeed, at a common base the two ends of the $j$-edge agree on whether their parts fix $i$, and if so they agree on its value. By connectedness all parts fixing $j$ have the same $i$-symbol. Hence $j\prec i$ or the two coordinates are exclusive.

Conversely, if $i\prec j$ then $A_i$ prescribes $j$. For exclusive coordinates the tiles on both $i$-sides leave $j$ free, and if $j\prec i$ the tiles on the side opposite the prescribed bit leave $j$ free. In each case $j\notin S_i$. Thus $S_i=N(i)$. \Cref{lb:connect} now gives connectivity both before and after deleting any one vertex.
\end{proof}

\paragraph{Reading an edge on two bits.}
A \emph{point word} on $i,j$ is a projection fixing both bits. Each neighbor of $i$ affects membership in $A_i$ and takes both values there, by the definition of a scope.
\begin{lemma}[Opposite corners]\label{corners}
In an extremal partition, $ij$ is an edge if and only if the projections of parts onto $i,j$ include two opposite point words. In that case they include at least three point words.
\end{lemma}
\begin{proof}
Opposite words rule out both directions of $\prec$. Conversely, on an edge, changing $j$ can change the activity of $i$. In the witnessing square, one $i$-edge lies in a single part and the other has its ends in different parts. Both ends of the latter must fix $j$ as well, giving $0b,1b$ for some $b$. Interchanging $i,j$ gives $a0,a1$ for some $a$.
\end{proof}

We will use the following consequence. If $u\prec x$, $uv$ is an edge and $vx$ is not, then $v\prec x$ with the same prescribed bit. Indeed, opposite point words on $u,v$ exhibit both values of $v$ with that bit of $x$, excluding both exclusivity and $x\prec v$.
\subsection{Projection ranks across a cut}\label{choose}

For a nonempty proper connected set $S$ of coordinates we can start an order with $S$ so that each coordinate of $S$ after the first splits its scope. If the complement is connected too, we can continue the order so that every interior coordinate splits its scope. This determines $r(S)$ exactly.

For adjacent $s,t$, the following lemma is the $st$-numbering result of Lempel, Even and Cederbaum~\cite{lec}, as stated in~\cite[p.~339]{even}. Even and Tarjan~\cite[Lemma~3 and the running time analysis on p.~344]{even} gave a linear-time algorithm for finding such an ordering. One can always add the edge $st$ if it is missing, since this doesn't affect the neighbors of any interior vertex. We include a proof.

\begin{lemma}[An order between two vertices]\label{order}
Let $s,t$ be distinct vertices of a 2-connected graph. There is an order from $s$ to $t$ in which every interior vertex has a neighbor before it and a neighbor after it.
\end{lemma}
\begin{proof}
Start with any $s$--$t$ path. Any remaining connected component has two distinct neighbors on the current vertex set, since deleting a sole attachment would disconnect the graph. Join two such neighbors by a path with interior in the component. Insert the new vertices, in path order, immediately after the earlier endpoint. Continue until all vertices are included.
\end{proof}

We call a set of coordinates connected if it induces a connected subgraph of $G$. Every nonempty prefix and suffix of the order in \Cref{order} is connected.

\begin{lemma}[Connected sets]\label{lb:proj-inequality}
For every nonempty proper connected set $S$,
\begin{equation*}
                r(S)\ge 2|S|\,,
\end{equation*}
with equality when $[n]\setminus S$ is connected too.
\end{lemma}
\begin{proof}
Identify the complement of $S$ to one vertex $t$, discarding loops and repeated edges. For $|S|\ge2$ the resulting graph is 2-connected. Deleting $t$ leaves $S$ connected, and deleting any other vertex preserves connectivity. Use \Cref{order} with $t$ last, then omit $t$. For a singleton take the sole possible order.

Each vertex of $S$ after the first has an earlier and a later neighbor, counting vertices outside $S$ as later. Its unique scope is therefore split. \Cref{rank-gain} gives
\begin{equation*}
             r(S)\ge r(\varnothing)+1+2(|S|-1)=2|S|\,.
\end{equation*}
If the complement is connected, order it by the same procedure, reverse its order and append it to $S$. Every interior vertex now has neighbors on both sides. As in the proof of \Cref{lb:equality}, the gains already account for $2n-1$ dimensions, so every step is exact.
\end{proof}

\paragraph{The kernel of averaging.}
Recall that $K_i(P)$ consists of those $f$ for which $(f,-f)$ belongs to the projected span on $P\cup\{i\}$. The columns of $M_i(P)$ always lie in this space. We now show when they exhaust it.

\begin{lemma}[Connected cuts]\label{cut}
Let $P,C$ partition $[n]\setminus\{i\}$ into nonempty connected sets, with $P$ meeting $N(i)$. Then $\dim K_i(P)\le2$. If $C$ also meets $N(i)$, then
\begin{equation}\label{columns}
       K_i(P)=\operatorname{col} M_i(P),\qquad
       \dim K_i(P)=\rank M_i(P)=2\,.
\end{equation}
In this case every $f\in K_i(P)$ takes equal values on equal rows of $M_i(P)$.
\end{lemma}
\begin{proof}
Both $P\cup\{i\}$ and its complement $C$ are connected. By Lemmas~\ref{rank-gain} and~\ref{lb:proj-inequality},
\begin{equation*}
       \dim K_i(P)=r(P\cup\{i\})-r(P)\le 2(|P|+1)-2|P|=2\,.
\end{equation*}
If $C$ meets $N(i)$, the cut splits the scope $N(i)$. \Cref{rank-gain} gives $\rank M_i(P)\ge2$, so its columns span $K_i(P)$. The last assertion follows by taking linear combinations of the columns.
\end{proof}

\paragraph{A test for a merger.}
A merger in a facet gives functions in $K_i(P)$. In \Cref{rec:section} we use them to compare the two facets. For a bit $z$ write $\Delta_z g=g|_{z=0}-g|_{z=1}$.

\begin{lemma}\label{test}
Let $R$ be a union of cells of the restriction to either $i$-facet, viewed on the coordinates off $i$. Suppose $z$ is free in $R$. For any partition $P,C$ of $[n]\setminus\{i\}$ with $z\in C$, fixing the bits in $C\setminus\{z\}$ arbitrarily gives
\begin{equation}\label{difference}
                \Delta_z\ind_{R\cap A_i}\in K_i(P)\,.
\end{equation}
\end{lemma}
\begin{proof}
Take the facet $i=0$ by symmetry and put $g=\ind_{R\cap A_i}$. In the original partition, give weight $2$ to the parts giving special cells in $R$, weight $1$ to the common parts in $R$ and zero to all others. The weighted sum of part indicators is
\begin{equation*}
       2(g,0)+(\ind_R-g,\ind_R-g)=(\ind_R+g,\ind_R-g)\,.
\end{equation*}
Fix $C\setminus\{z\}$ and take the difference of the two $z$-slices. Both slices belong to $\V(P\cup\{i\})$, and the $\ind_R$ terms cancel. This leaves $(\Delta_z g,-\Delta_z g)$, as required.
\end{proof}

\subsection{Choosing the coordinate}\label{sec:cut}

Suppose that $n\ge4$. Our first guess would be to choose $i$ minimizing $|\mathcal T(i)|$. This works if $G$ remains connected after deleting any two vertices. Otherwise, we first choose two vertices $s,t$ whose removal disconnects $G$, and a connected component $X$ of $G-\{s,t\}$, minimizing
\begin{equation*}
 (|\mathcal T(X)|,|X|)
\end{equation*}
in lexicographic order over all such choices. If there is no such pair, put $X=[n]$. We choose $i\in X$ minimizing $|\mathcal T(i)|$.

\begin{lemma}\label{local}
No $j$ satisfies $j\prec i$, and at least two parts leave $i$ free. Also $G-\{i,h\}$ is connected for every $h\in N(i)$. If $|N(i)|\ge3$, then $G-i$ is 2-connected and some $a\in N(i)$ has $G-a$ 2-connected as well.
\end{lemma}
\begin{proof}
\emph{Excluding predecessors.}
If $j\prec i$ then $\mathcal T(j)\subsetneq\mathcal T(i)$, since both bits of $i$ occur. This excludes $j\in X$.

Suppose $X\ne[n]$ and call the components of $G-\{s,t\}$ other than $X$ exterior components. If $j$ belongs to such a component $Y$, the relation $j\prec i$ propagates throughout $Y$ with the same prescribed bit, since no vertex of $Y$ is adjacent to $i$. Thus
\begin{equation*}
            \mathcal T(Y)\subsetneq\mathcal T(i)\subseteq\mathcal T(X)\,,
\end{equation*}
contradicting the choice of $X$. Finally each of $s,t$ has a neighbor in every exterior component by 2-connectivity. If $s\prec i$ or $t\prec i$, the relation propagates to such a neighbor as well.

\emph{Two parts free on $i$.}
When $X\ne[n]$, take an exterior vertex $y$. It is nonadjacent to $i$, so it is exclusive with $i$ or $i\prec y$. Thus for some bit $b$ every part fixing $y=b$ leaves $i$ free. There are at least two such parts since $A_y$ is noncubical.

When $X=[n]$, take a part leaving two coordinates $j,k$ free. Such a part exists since $2^n>2(2n-1)$. If every other part fixed both $j,k$, then $jk$ would be an edge since both values of each bit occur among those parts. Yet $A_j$ would be independent of $k$, since only the chosen part leaves $j$ free and it leaves $k$ free too. Thus one of $j,k$ is free in two parts, and so is $i$ by minimality.

\emph{Connectivity.}
Only $X\ne[n]$ needs proof. For $x\in X$ and $v\in(X\cup\{s,t\})\setminus\{x\}$, the graph $G-\{x,v\}$ is connected. Indeed, all exterior components and the surviving vertices of $\{s,t\}$ stay together, since each exterior component attaches to both $s,t$. Any other component would be a proper subset of $X$, contradicting minimality since its family of parts is contained in $\mathcal T(X)$. This proves the assertion for $x=i$ and $v\in N(i)$.

If $|X|\ge2$, we claim that $G-x$ is 2-connected for every $x\in X$. It remains to delete an exterior vertex $v$ along with $x$. Every component of $X\setminus\{x\}$ attaches to both $s,t$ by the preceding paragraph applied to $\{x,s\}$ and $\{x,t\}$. There is at least one such component, so $s,t$ remain connected. Every surviving exterior vertex can reach one of them in $G-v$ before entering $X$. This proves the claim.

If $|N(i)|\ge3$, at least one neighbor $a$ of $i$ lies in $X$. Apply the claim to $i$ and $a$.
\end{proof}

\subsection{Finding two tiles}\label{sec:force}

Let $i$ be as in \Cref{local} and $N=N(i)$. Every nonneighbor of $i$ is exclusive with $i$ or prescribed by it. All parts fixing $i$ therefore have the same word on the exterior coordinates, those outside $N\cup\{i\}$. After flips we have
\begin{equation*}
            A_i=B\times\{0\}^{J}\times\Q^{F},\qquad B=B_i\subseteq\Q^N\,,
\end{equation*}
where $J,F$ are the prescribed and free exterior coordinates. Erasing the common exterior word gives two tilings of $B$. They share no tile, and within either tiling no union of two or more tiles is a subcube. Restoring the exterior symbols would give a merger in either case.

If $|N|=2$, the noncubical set $B$ consists of two opposite corners or three corners. Two opposite corners would force shared tiles. On three corners each tiling must consist of two tiles, since three singletons would admit a merger. Henceforth assume $|N|\ge3$.

\paragraph{The first two neighbors.}
For distinct $a,b\in N$, let $V_\epsilon$ be the real span of the indicators of the tiles on side $i=\epsilon$ projected onto $a,b$.

\begin{lemma}\label{gain}
There are $a,b\in N$ for which
\begin{equation*}
     r(\{i,a,b\})=6 \qquad\text{and}\qquad \dim(V_0\cap V_1)\le2\,.
\end{equation*}
\end{lemma}
\begin{proof}
Choose $a\in N$ as in \Cref{local}. Order $G-i$ from $a$ to another neighbor of $i$ by \Cref{order}. Let $b$ be the second neighbor of $i$ in this order. Let $P$ be the prefix through $b$ and $C$ the remaining suffix. Both are connected. All other neighbors of $i$ lie in $C$, and there is at least one. Since $G-a$ is 2-connected, $G-\{a,b\}$ is connected, so each component of $G-\{i,a,b\}$ contains a neighbor of $i$. Thus every component meets $C$. The triple and its complement are therefore connected, giving rank six by \Cref{lb:proj-inequality}.

On $P\setminus\{a,b\}$ all parts fixing $i$ have the same exterior word $D$. If $f\in V_0\cap V_1$, we can realize $\ind_D f$ on either $i$-side separately in $\V(P\cup\{i\})$. Subtracting gives $\ind_D f\in K_i(P)$. This map is injective, so \Cref{cut} gives the second bound.
\end{proof}

\paragraph{Two diagonal blocks.}
Identify each symbol $0,1,*$ with its one-bit indicator. Any two distinct symbols form a basis of $\mathbb R^2$. We use this twice to recognize subcubes from the matrix $M_i(P)$.

\begin{lemma}\label{two-products}
Suppose $a,b$ are distinct neighbors of $i$ and
\begin{equation}\label{two-terms}
       \ind_{A_i}=u_0v_0\ind_{D_0}\ \pm\ u_1v_1\ind_{D_1}\,,
\end{equation}
where $u_0,u_1$ are distinct symbols on $a$, $v_0,v_1$ are distinct symbols on $b$, and $D_0,D_1$ are nonempty sets on the remaining coordinates off $i,a,b$. Then both $D_0$ and $D_1$ are subcubes.
\end{lemma}
\begin{proof}
Order $G-i$ from $a$ to $b$ by \Cref{order}. For each nonempty proper prefix $P$ with suffix $C$, \Cref{cut} gives $\rank M_i(P)=2$. Here $a\in P$ and $b\in C$. Write $H_j$ for the matrix of $\ind_{D_j}$ across $P\setminus\{a\},C\setminus\{b\}$. Using the bases $(u_0,u_1)$ on $a$ and $(v_0,v_1)$ on $b$, the coefficient matrix of~\eqref{two-terms} becomes
\begin{equation*}
              \begin{pmatrix} H_0 & 0 \\ 0 & \pm H_1 \end{pmatrix}.
\end{equation*}
These invertible changes of basis preserve rank. Both blocks are nonzero, so each has rank one. Hence each $D_j$ is a Cartesian product across every prefix cut in the induced order on the remaining bits. Splitting off one bit at a time expresses $D_j$ as a product of one-bit sets.
\end{proof}

\begin{lemma}\label{puncture}\label{pair:certificate}
For the pair in \Cref{gain}, at least one of $V_0,V_1$ has dimension at most two.
\end{lemma}
\begin{proof}
With $i$ retained, the two tilings have disjoint supports. Thus
\begin{equation*}
          V_0\oplus V_1\subseteq\V(\{i,a,b\}),\qquad
          \dim V_0+\dim V_1\le6\,.
\end{equation*}
Suppose both dimensions are at least three. Then equality holds and the direct sum is the whole projected space. Consequently every $(f,f)\in\V(\{i,a,b\})$ gives a function $f\in V_0\cap V_1$. This applies to the constant $1$ and to the indicator of the projection of each common cell onto $a,b$.

Some common cell has proper projection $W$ on $a,b$. Otherwise all common cells would leave both bits free, so their complement $A_i$ would be independent of both. By \Cref{gain},
\begin{equation*}
                V_0\cap V_1=\Span\{1,\ind_W\}\,.
\end{equation*}
If $W$ were an edge, all common projections would ignore its free bit, and so would $A_i$. Hence $W$ is a point, say $11$ after flips. The only possible common words are now $\st\st$ and $11$, since the complement of a point is not a subcube.

Let $D$ consist of the assignments off $i,a,b$ over which there is no common $\st\st$, and let $L$ consist of those with a common $11$. Then $\varnothing\ne L\subseteq D$ and
\begin{equation*}
          \ind_{A_i}=\ind_D-\ind_{a=b=1}\ind_L\,.
\end{equation*}
\Cref{two-products} with words $\st\st$ and $11$ makes $D,L$ subcubes. The cylinder over $D$ is tiled by all parts fixing $i$ and the common $11$ parts. Irreducibility makes it the whole cube. Now all common cells together tile the proper subcube $11\times L$ with $i$ free. There are at least two of them, a contradiction.
\end{proof}

\begin{proposition}\label{force}
For the coordinate chosen in \Cref{sec:cut}, one tiling of $B$ consists of just two tiles.
\end{proposition}
\begin{proof}
The case $|N|=2$ was settled above. For $|N|\ge3$ take the tiling from \Cref{pair:certificate}. Its projected words on $a,b$ vary in both positions, since $B$ allows both values of each bit and depends on both. Two projected words therefore differ in both positions. Indeed, take two differing on $a$. If they agree on $b$, a third differing on $b$ differs from at least one of the first two on $a$ as well.

Write these words as $u_0v_0,u_1v_1$. Their indicators are independent and so span the projected space of this tiling. In the bases $(u_0,u_1)$ and $(v_0,v_1)$ they are the two diagonal matrix units. Every projected word has rank one as a $2\times2$ matrix, so its diagonal expansion has just one nonzero entry. As an indicator it must therefore equal one of the two original words.

Group the tiles by their projected words and restore the common exterior symbols. This gives~\eqref{two-terms} with a plus sign, where $D_j$ is the union of the remaining words in group $j$. Both $D_j$ are subcubes by \Cref{two-products}. Thus each group consists of a single tile by irreducibility.
\end{proof}

\subsection{Choosing the facet}\label{rec:section}

If discarding the two tiles gives a merger, we can switch facets at the same coordinate.

\begin{theorem}\label{rec:direct}
Suppose no $j$ satisfies $j\prec i$, at least two parts are free on $i$, and $G-\{i,h\}$ is connected for every $h\in N(i)$. If an $i$-facet restriction deletes exactly two parts and is reducible, then $|N(i)|=2$ and the opposite facet is valid.
\end{theorem}

\paragraph{The two discarded tiles.}
Retain $i=0$. As in \Cref{sec:force}, write $N=N(i)$ and $A_i=B_i\times\{0\}^J\times\Q^F$. Drop the exterior word and call the two discarded tiles of $B_i$ the \emph{marks}. Some retained tile meets both marks, since otherwise each mark would be a shared tile or a cubical union of several tiles. Either gives a merger in $\scp$.

The marks are disjoint, so they fix some bit to opposite values. We claim that they conflict on just one bit $h$. Two conflicts would force the tile meeting both to contain a point outside their union, taking one conflicting bit from each mark. Every other bit of $N$ is fixed in exactly one mark, since it varies in $B_i$ and affects membership. Thus exactly one $h$-edge joins the marks, and the tile meeting both is this edge, since all its points lie on such edges.

Write $L=N\setminus\{h\}$ and partition it into the sets $L_b$ of bits fixed by mark $b$, allowing empty sets. Restore the exterior word. After flips the marks and the joining cell are
\begin{equation*}
 U_b=\{J=0,h=b,L_b=0\}\quad (b=0,1),\qquad E=\{J=0,L=0\}\,.
\end{equation*}
For $a\in L_b$, the special cell through $J=0,L=e_a,h=1-b$ fixes $a=1$ since it misses $E$, and $h=1-b$ since flipping $h$ leaves $A_i$. Together with $U_b$ it gives opposite point words on $h,a$. Thus $ha$ is an edge by \Cref{corners}.

\begin{proof}[Proof of \Cref{rec:direct}]
Let $R$ be a merger in the retained facet and put $g=\ind_{R\cap A_i}$. The merger contains some specials and omits others, since a merger containing none or all extends freely across $i$. It contains a common cell too, since a merger of specials alone lifts on the retained side.

We say that $R$ cuts a mark if it meets it without containing it. The merger cuts some mark $U_b$. Otherwise it would contain one mark and miss the other, impossible since the cell $E$ meets both. Thus $R$ fixes a bit~$a$ free in $U_b$. Since $R$ contains a special it is free on $F$, so $a\in L_{1-b}$.

\emph{A bit freed by the merger.}
We claim that $R$ frees a bit of $J\cup L_b$. Otherwise $R$ lies in $\{J=0,L_b=0\}$. Any common cell in $R$ lies outside $A_i$ and hence on $h=1-b$. Since $R$ also meets $U_b$, it frees $h$. Flipping $h$ at a point of this common cell enters $U_b$, giving an $h$-edge in $R$ crossing the boundary of $A_i$.

For $C=\{h\}$ the other side $P=[n]\setminus\{i,h\}$ is connected and contains $a$. \Cref{cut,test} put $\Delta_h g$ in the span of the indicators of the two $h$-sections of $A_i$. On their nonempty intersection $\Delta_h g$ vanishes, so the two coefficients sum to zero. At the crossing edge $\Delta_h g$ agrees with $\Delta_h\ind_{A_i}$, giving
\begin{equation*}
                \Delta_h g=\Delta_h\ind_{A_i}\,.
\end{equation*}

Thus $R$ contains every crossing $h$-edge, in particular those over $J=0,L=e_c$ for every $c\in L$. These edges take both values of $a$ unless $L=\{a\}$. Since $R$ fixes $a$, we get $L=\{a\}$ and $R=\{J=0,a=1\}$. Its common cells tile the missing corner $J=0,a=1,h=1-b$. Together with the parts fixing $i$ they tile the cylinder $J=0$ in $\scp$. Irreducibility forces $J=\varnothing$, but then all common cells tile one proper subcube, contradicting their number.

\emph{Two cuts.}
Take any $z\in J\cup L_b$ free in $R$ and any $x\in R\cap U_b$. Let $P,C$ partition $[n]\setminus\{i\}$ into connected sets both meeting $N$, with $a\in P$ and $z\in C$. We claim that
\begin{equation*}
              M_i(P)[x|_P,\cdot]\ne M_i(P)[x^{\oplus a}|_P,\cdot]\,,
\end{equation*}
where $\oplus a$ flips bit~$a$. Indeed, fixing $C\setminus\{z\}$ as in $x$, \Cref{test} puts $\Delta_z g$ in $K_i(P)$. Its values on these rows are $1$ and $0$, since flipping $z$ at $x$ leaves $A_i$ and flipping $a$ leaves $R$ regardless of $z$. By \Cref{cut} the rows must differ. Since $U_b$ ignores $a$, \emph{only $U_{1-b}$ can distinguish the rows}.

Let $Y$ be the component of $z$ in $G-\{i,h,a\}$. If $Y$ meets $N$, take $C=Y$. Then $P$ is connected since $ha$ is an edge and each remaining component attaches to $h$ or $a$ in $G-i$. But $h=b$ on both rows, excluding $U_{1-b}$. Thus $Y$ misses $N$ for every such $z$. Hence $z\in J$ and $R$ fixes $L_b$.

Suppose $c\in N\setminus\{h,a\}$. Since $c\notin Y$, it is nonadjacent to $z$. Thus $i\prec z$ propagates along $ic$ to $c\prec z$ with the same prescribed bit $0$ by \Cref{eqgraph}. Flipping $z$ at $x$ therefore reaches a cell free on $c$. This cell lies in $R$, so $R$ frees $c$. Thus $c\in L_{1-b}$ and we may choose $x\in R\cap U_b$ with $x_c=1$.

Now take $C=Y\cup\{h\}$. Since $Y$ misses $N$, its only possible attachments are $h,a$, and it has both by 2-connectivity. Thus $C$ is connected. So is $P$, since in the connected graph $G-\{i,h\}$ the set $Y$ attaches only at $a$. This time $c=1$ on both rows excludes $U_{1-b}$, again a contradiction.

We conclude that $N=\{h,a\}$. The three corners of $B_i$ admit just two tilings without a merger, each with two tiles. Thus the opposite restriction also deletes two parts.

\emph{The two facets cannot both fail.}
Suppose there is a merger $R'$ on the opposite side. The roles of $h$ and $a$ are reversed, while $J,F$ are unchanged. The same argument gives a bit $z'\in J$ free in $R'$. We may choose $z,z'$ in the same component $C$ of $G-\{i,h,a\}$. Otherwise they are nonadjacent and jointly fixed, say $z\prec z'$ after interchanging sides. Flipping $z'$ at a special in $R'$ reaches a cell free on $z$, since fixing $z$ forces $z'=0$. Thus $R'$ also frees $z$.

Put $P=[n]\setminus(C\cup\{i\})$. Again $P$ is connected, so $\dim K_i(P)\le2$ by \Cref{cut}. Set the $C$-bits to zero. On this slice the indicators of
\begin{equation*}
                   A_i,\qquad R\cap A_i,\qquad R'\cap A_i
\end{equation*}
all lie in $K_i(P)$. The first is a column of $M_i(P)$. The other two follow from \Cref{test} using $z,z'$, since $A_i$ prescribes both bits to zero.

The first two indicators are independent and constant on each retained tile. The third cuts a retained tile, since the retained tiles are the discarded marks for $R'$. Slicing preserves these facts because all tiles have the same nonempty exterior factor on $C$. This contradicts the dimension bound. \Cref{extension} gives tightness, so the opposite facet is valid.
\end{proof}

\begin{proof}[Proof of \Cref{thm:classification}]
Sections~\ref{sec:cut}--\ref{sec:force} give $i$ satisfying the hypotheses of \Cref{rec:direct}, with a two-tile side. Discard those two tiles. The restriction is tight by \Cref{extension}. If it is reducible, \Cref{rec:direct} gives a valid restriction at the other value of the same coordinate.

Iterate these restrictions to dimension three. \Cref{examples} identifies the final partition as $\mathcal S_3$, and \Cref{extension} reverses each step and proves the converse.
\end{proof}

\section{Maximum size}\label{sec:max}

In this section we analyze the modification suggested at the end of~\cite[Section~3.3]{main}. We write $N=2^n$ and $V_j=\{x\in\Q^n:|x|\equiv j\pmod 3\}$ for $j=0,1,2$, where $|x|$ is the Hamming weight of $x$. We will freely identify a vertex with the set of its $1$'s. Notice that $|V_j|=N/3+O(1)$, as can be seen by expanding $(1+\omega)^n$ for a primitive cube root of unity $\omega$ and using $|1+\omega|=1$.

\subsection{The construction}

Choose a prime $p$ between $\sqrt n$ and $2\sqrt n$, which exists by Bertrand's postulate. Assign to each coordinate $i$ a nonzero hash value $h(i)\in\mathbb Z_p$, as evenly as possible. The hash of a vertex is $h(X)=\sum_{i\in X} h(i)$. Consider the bipartite graph between $V_1$ and $V_2$ in which we connect $X\in V_1$ to $X\cup\{i\}$, where $i\notin X$, if
\begin{equation*}
 h(i)=h(X) \quad\text{or}\quad h(i)=h(X)+1\,.
\end{equation*}
The construction in~\cite[Section~3.3]{main} uses only the first option, with a different choice of $p$.

Choose a uniformly random maximum matching of this graph. The initial subcube partition $C_1$ consists of the edges of the matching, together with a point for each remaining vertex. As long as there is a proper subcube which is a union of two or more parts, merge these parts. Denote the resulting irreducible subcube partition by $C_2$.

\begin{theorem}\label{thm:two}
With probability at least $1-e^{-n^2}$ for all sufficiently large $n$, every sequence of merges to irreducibility gives a tight partition with at least $(2/3-Cn^{-1/2})N$ parts, for some absolute constant $C$.
\end{theorem}

Why should the second option help? Let us call the vertices in $V_1,V_2$ \emph{lower} and \emph{upper} vertices, respectively, and call both kinds \emph{active}. Denote the set of unmatched active vertices by $D$. We have
\begin{equation*}
 |C_1|=|V_0|+|D|+\frac{N-|V_0|-|D|}{2}
      =\frac23 N+\frac{|D|}{2}+O(1)\,.
\end{equation*}
It might seem that the more unmatched vertices the better. However, unmatched vertices also make it easier to merge parts. Following the argument in~\cite[proof of Theorem~3.2]{main}, we will show that with high probability the merging process costs us $O(|D|+N/p)$ parts.

In the original construction, once we know the hash of either endpoint of a matching edge, we know the hash value of its direction. Consequently the matching problem breaks up into many separate problems, and in each of them we lose at least the difference in size between the two sides. The second option allows us to compensate for a surplus in one problem by a deficit in the next one. The main point of the proof is to show that this reduces the bound on $|D|$ from $O(N\sqrt{p/n}+N/p)$ to $O(Np/n+N/p)$.

\subsection{Two estimates on the hash}

We will need two estimates similar to the ones used in~\cite[Lemmas~3.3 and~3.5]{main}. We refer to $h(i)$ also as the \emph{label} of coordinate $i$. A free label of a subcube is a label of one of its free coordinates.

\begin{lemma}[Joint weight and hash]\label{lem:A}
Fix $0<\gamma\le1$. Let $X_1,\ldots,X_k$ be independent fair bits with nonzero labels $a_1,\ldots,a_k$ containing at least $\gamma p$ distinct residues. For arbitrary fixed contributions $w_0,h_0$, put
\begin{equation*}
 W=w_0+\sum_i X_i\pmod3,\qquad
 \Sigma=h_0+\sum_i a_iX_i\pmod p\,.
\end{equation*}
For all $w,s$, the probability that $W=w$ and $\Sigma=s$ is $1/(3p)+O_\gamma(e^{-c_\gamma p})$ for some $c_\gamma>0$.
\end{lemma}
\begin{proof}
For a character with frequencies $(u,v)\in\mathbb Z_3\times\mathbb Z_p$, the multiplier at a bit of hash value $a$ has modulus
\begin{equation*}
 \left|\frac{1+e^{2\pi i(u/3+va/p)}}2\right|
 =\bigl|\cos\bigl(\pi(u/3+va/p)\bigr)\bigr|\,.
\end{equation*}
The factors multiply over the bits. If $v=0$ and $u\ne0$, every factor has modulus $1/2$. If $v\ne0$, the phases $u/3+va/p$ for distinct $a$ are distinct points of a shifted grid of spacing $1/p$ modulo one. At most $2\delta p+2$ grid points lie within distance $\delta$ of an integer. For $\delta=\gamma/8$ and large $p$, at least $\gamma p/2$ of the distinct labels therefore give factors at most $\cos(\pi\delta)<1$. Every nonconstant Fourier coefficient is exponentially small, and inversion gives the result.
\end{proof}

\begin{lemma}\label{lem:B}
There are constants $\eta>0$ and $k_0$ such that for all sufficiently large $p$ the following holds. If a subcube $F$ of dimension $k\ge k_0$ has $r\le\eta p$ free labels and $B\subseteq\mathbb Z_p$ has size at most $4r$, then a uniform vertex $\mathbf x$ of $F$ satisfies
\begin{equation*}
 \Pr[h(\mathbf x)\in B]\le 1/4\,.
\end{equation*}
\end{lemma}
\begin{proof}
We include a short proof. Suppose first that we keep just one free coordinate of each label, fixing the rest arbitrarily. Write $A$ for the set of these $r$ labels, and let $\|t\|$ denote the distance of $t$ from the nearest integer. By Fourier inversion, the probability of any particular hash value is at most
\begin{equation*}
 \frac1p\sum_{v\in\mathbb Z_p}\prod_{a\in A}|\cos(\pi va/p)|
 \le \frac1p\sum_{v\in\mathbb Z_p} e^{-2f(v)},\qquad
 f(v)=\sum_{a\in A}\|va/p\|^2\,.
\end{equation*}
We would like to show that this is at most $1/p+O(r^{-3/2})$.

Put $S_t=\{v:f(v)\le t\}$. If $v\in S_{r/100}$ then
\begin{equation*}
 \sum_{a\in A}\cos(2\pi va/p)\ge r-2\pi^2 f(v)\ge r/2\,.
\end{equation*}
Since $\sum_v|\sum_{a\in A}e^{2\pi iva/p}|^2=pr$ by orthogonality, we get $|S_{r/100}|\le 4p/r$. Suppose that $r>4$. For $0<t\le r/100$ put $\ell=\lfloor\sqrt{r/(100t)}\rfloor$. The triangle inequality for $\sqrt f$ shows that the sum of $\ell$ copies of $S_t$ is contained in $S_{r/100}$. By the Cauchy--Davenport theorem this sumset has size at least $\min(p,\ell(|S_t|-1)+1)$. Consequently
\begin{equation*}
 |S_t|-1\le \frac{4p}{r\ell}=O\left(\frac{p\sqrt t}{r^{3/2}}\right)\,.
\end{equation*}
Integrating $2e^{-2t}(|S_t|-1)$ from zero to infinity, using the trivial bound $p$ beyond $r/100$, gives $\sum_{v\ne0}e^{-2f(v)}=O(p/r^{3/2})$, as needed.

We conclude that the probability in the statement of the lemma is at most $4r/p+O(1/\sqrt r)$. Taking $\eta$ small enough, this proves the lemma for $r$ larger than some absolute constant. For bounded $r$, keep only the $s\ge k/r$ free coordinates of a most frequent label. Since this label is nonzero, the same Fourier bound on a single atom is now
\begin{equation*}
 \frac1p\sum_{v\in\mathbb Z_p}e^{-2s\|v/p\|^2}\le \frac1p+O(1/\sqrt s)\,,
\end{equation*}
by comparison with the Gaussian integral. Taking $k_0$ and $p$ large enough completes the proof.
\end{proof}

\subsection{Decomposing the graph}
Let $I_a$ denote the class of coordinates with label $a$, and let $m_a=|I_a|$. In particular $m_0=0$. Put $m=\min_{a\ne0}m_a=\Theta(\sqrt n)$ and $\delta=1/2$ in $\mathbb Z_p$. Why divide by two? If a lower vertex has hash $\beta$, the two possible labels of a direction are $\beta$ and $\beta+1$. Writing $a=\beta+\delta$, these become $a-\delta$ and $a+\delta$.

Let $t(X)$ be the vector with entries $t_a(X)=|X\cap I_a|$, with a zero entry for the dummy class $I_0$. If $e_a$ is the unit vector at label $a$, assign each active vertex the index
\begin{equation}
 b(X)=
 \begin{cases}
 t(X)-e_{h(X)+\delta}, & |X|\equiv1\pmod3,\\
 t(X)-e_{h(X)/2}-e_{h(X)/2+\delta},& |X|\equiv2\pmod3.
 \end{cases}\label{eq:two-block}
\end{equation}
If a lower vertex has hash $\beta$, adding a bit of hash value $\beta$ gives upper hash $2\beta$, and adding a bit of hash value $\beta+1$ gives upper hash $2\beta+1$. Substituting in~\eqref{eq:two-block} shows that both edges preserve the index. A block consists of the active vertices of one index, allowing negative entries. For an index $b$, the lower type $L_a$ and upper type $R_a$ have count vectors $b+e_a$ and $b+e_a+e_{a+\delta}$, respectively. A type is empty if its count vector is impossible or fails the weight or hash condition. The only possible neighbors of vertices in $L_a$ belong to $R_{a-\delta}$ and $R_a$. Thus, at the level of types, we have a cycle (possibly with some vertices missing), a portion of which looks as follows.
\begin{equation*}
 \cdots\; L_{a-\delta}\mathbin{-}R_{a-\delta}\mathbin{-} L_a\mathbin{-}R_a\mathbin{-}L_{a+\delta}\;\cdots
\end{equation*} Indeed, the hash of each vertex in $L_a$ is $a-\delta$, and adding a label $a-\delta$ or $a+\delta$ gives precisely those two upper types. 

It follows that choosing a uniformly random maximum matching amounts to choosing, independently in each block, a uniformly random maximum matching of that block.

\subsection{Counting unmatched vertices}

Suppose for a moment that all types in a block have the same size. We could send half of each $L_a$ to each of its two neighbors, obtaining a perfect fractional matching. In reality, the sizes differ slightly. We will change the fraction sent to each neighbor so as to fill up the upper types one by one. Occasionally we will have to start afresh, leaving some vertices unmatched. Our goal is to show that on average this happens only a constant number of times per block, when we weight the blocks appropriately.

\begin{lemma}\label{lem:two-deficit}
Every maximum matching leaves $O(N/\sqrt n)$ active vertices unmatched.
\end{lemma}
\begin{proof}
We first discard vertices with a negative block entry. If the negative entry is in a nonzero class, that class is empty at the vertex, which costs at most $Np2^{-m}$ vertices. A negative entry in the zero class requires lower hash $-\delta$ or upper hash $0$ or $-1$. These cost $O(N/p)$ by \Cref{lem:A}, applied to all the bits. We may also discard the blocks in which some $b_a$ with $a\ne0$ differs from $m_a/2$ by more than $m_a/32$. Each count at a vertex differs from its block entry by at most one, so the binomial tail bound gives a cost of $O(Np e^{-cm})$.

The remaining indices satisfy $\sum_a b_a\equiv0\pmod3$ and $\sum_a a b_a=-\delta$ in $\mathbb Z_p$, by~\eqref{eq:two-block}. For a fixed such block put $W=\prod_{a\ne0}\binom{m_a}{b_a}$. For types not involving label zero, in units of $W$ the sizes of $L_a$ and $R_a$ are $r_a$ and $r_ar_{a+\delta}$, where
\begin{equation*}
 r_a=\frac{m_a-b_a}{b_a+1}\qquad(a\ne0)\,.
\end{equation*}
These formulas are the consecutive binomial ratios. Temporarily set $r_0=1$ and include the three missing types $L_0,R_0,R_{-\delta}$ as formal types. Deleting them after balancing removes only $O(1)$ units of matched mass per block, since all ratios in a retained block lie in $[3/4,5/4]$ for large $n$.

We use independent binomial counts $B_a\sim\operatorname{Bin}(m_a,1/2)$ for nonzero $a$ to average over blocks, since their joint probability at $b$ equals $W/N$. In this calculation set $r_a=1$ outside the indicated central range and keep $r_0=1$. The identity
\begin{equation*}
 \binom{m_a}{t}\frac{m_a-t}{t+1}=\binom{m_a}{t+1}
\end{equation*}
gives mean $1-2^{-m_a}$ before the cutoff. The cutoff changes it by $O(e^{-cm})$ by the binomial tail bound and the bound $r_a\le m_a$ for the original ratio. In the central range, $|r_a-1|\le C(|B_a-m_a/2|+1)/m_a$. Hence $\E(r_a-1)=O(e^{-cm})$ and $\E[(r_a-1)^2]=O(1/m)$.

Order the labels cyclically in steps of $\delta$, and use consecutive indices $i,i+1$ for consecutive labels. Send $1/2+s_i$ from $L_i$ to $R_{i-1}$ and the rest of its size $r_i$ to $R_i$. These amounts are nonnegative when $|s_i|\le1/4$. The excess at $R_i$ is
\begin{equation*}
 s_{i+1}-s_i-r_i(r_{i+1}-1)\,.
\end{equation*}
Split the steps into two arcs of nearly equal length. Start each arc with $s_i=0$. At a step let $z=s_i+r_i(r_{i+1}-1)$. Take $s_{i+1}=z$ if $|z|\le1/4$, and otherwise set $s_{i+1}=0$. Also set it to zero at the end of each arc. Only resets create an excess or shortfall, of magnitude $|z|=O(1)$. Trim any excess at an upper type. Each trimmed unit leaves one lower unit unmatched, and each shortfall leaves one upper unit unmatched.

How often do we have to start afresh? Consider one arc at a time, under the independent binomial distribution, without conditioning on either congruence. When we have exposed the ratios up to and including $r_i$, we know $s_i$ but have no information about $r_{i+1}$. Denoting conditional expectation by $\E_i$, we get
\begin{equation*}
 \E_i[z^2]-s_i^2=2s_i r_i\E[r_{i+1}-1]+r_i^2\E[(r_{i+1}-1)^2]=O(1/m)\,.
\end{equation*}
On the other hand, $s_{i+1}^2\le z^2-\frac1{16}\ind_{\{|z|>1/4\}}$. Taking expectations and summing along the arc, the terms involving the $s_i^2$ telescope. Thus the expected number of times we leave the interval is $O(p/m)$. Including the end of the arc, the expected number of unmatched units is $O(1+p/m)$.

Why did we split the cycle into two arcs? We have yet to take into account the condition $\sum_a a b_a=-\delta$.

The number $Z$ of unmatched units arising from one arc depends on at most $\lceil p/2\rceil+1$ counts. Conditional on them, the unrevealed fair bits include at least $p/3$ distinct labels for large $p$. \Cref{lem:A} bounds the conditional probability of the required hash by $O(1/p)$. Consequently the contribution of this arc, summed over all retained blocks, is at most
\begin{equation*}
 N\E\left[Z\ind_{\{\sum_{a\ne0}aB_a=-\delta\}}\right]
 \le O(N/p)\E Z=O(N/p+N/m)\,.
\end{equation*}
Here we used $\Pr[(B_a)_{a\ne0}=(b_a)_{a\ne0}]=W/N$ and dropped the weight congruence and the central range restriction, since $Z$ is nonnegative. Deleting the three formal types costs $O(N/p)$ by the same hash estimate without conditioning. 

Between incident nonempty types the graph is biregular, since permutations within the classes are transitive on each side. Distributing each allocated mass uniformly over the edges of its incidence gives a fractional matching after converting back from units of $W$. By bipartite matching integrality an ordinary matching has at least this mass. Thus a maximum matching has deficit $O(N/p+N/m)=O(N/\sqrt n)$.
\end{proof}

\subsection{Subcubes with many free labels}

Call a subcube $F$ \emph{closed} if it is a union of parts of $C_1$. Equivalently, no matching edge crosses $F$, that is, has exactly one endpoint in $F$. Every part of $C_2$ is closed.

For the original construction, the proof of~\cite[Lemma~3.9]{main} shows that for any fixed $c\in(0,1)$, with high probability every proper subcube with at least $cp$ free labels is crossed by a matching edge. The difficulty with repeating the argument here is that some edges of the graph might not belong to any maximum matching. Fortunately, it suffices to show that if such a subcube is closed then it contains many unmatched vertices.

\begin{lemma}\label{lem:two-large}
Fix $\eta>0$. With probability at least $1-e^{-n^2}$ for all sufficiently large $n$, every closed proper subcube $F$ with at least $\eta p$ distinct free labels satisfies $|D\cap F|\ge |F|/4$.
\end{lemma}
\begin{proof}
Suppose first that all coordinates of some nonzero label class are free in $F$. In the cyclic order of hash values with step $\delta$, removing zero leaves a path through the nonzero labels. Since $F$ is proper, this path has a fully free class $j$ next to a class $a=j\pm \delta$ with a fixed coordinate $i$. For a lower endpoint $X$, set the $j$-bits and bit $i$ to zero, respect all the other fixed bits, and vary one free bit for each available label outside $\{a,j\}$. Fix the remaining bits. \Cref{lem:A} gives $\exp(c_\eta p)$ assignments with $|X|\equiv1\pmod3$ and $h(X)=j-\delta$, for some $c_\eta>0$ after decreasing it if needed. Both labels $j\pm \delta$ are allowed to move, so the edge in direction $i$ crosses $F$. The assignments give distinct count vectors and thus distinct block indices $t(X)-e_j$.

Each such block has entry $b_j=-1$. Its only possible lower type is $L_j$, and its only possible upper types are $R_{j-\delta}$ and $R_j$. Let $U$ be the upper type containing the upper endpoint of our crossing edge, and let $A$ consist of all edges between $L_j$ and $U$. All vertices in $U$ have the same degree $d$, and all their neighbors belong to $L_j$. Write $K$ for the number of selected edges in $A$. In a maximum matching, each edge from an unmatched vertex of $U$ goes to a matched lower vertex. Replacing that lower vertex's matching edge gives $d(|U|-K)$ switches. A reverse switch is specified by a selected edge of $A$ and one of at most $n$ former edges at its lower endpoint. Double counting over uniform maximum matchings gives $d(|U|-\E K)\le n\E K$. Permutations within classes act transitively on the edges of $A$, so our crossing edge is chosen with probability $\E K/(d|U|)\ge1/(2n)$. The independent blocks give a miss probability at most $\exp(-\exp(c_\eta p)/(2n))$.

Now suppose each nonzero label class has a fixed coordinate. For every nonzero label choose one such coordinate. Swap the moving coordinate of any internal edge of $F$ with the chosen fixed coordinate of that label. If the fixed bit is zero the lower endpoint stays in $F$, and if it is one the upper endpoint stays in $F$. Thus the swap gives a crossing edge in the same block with the same selection probability. Given the crossing edge, the old moving coordinate specifies its preimage, so there are at most $n$ preimages.

In block $B$ let $I_B$ and $C_B$ count the selected internal and crossing edges, respectively, and put $v_B=|F\cap B|$ and $v_*=\max_B v_B$. The swap yields
\begin{equation*}
 \E I_B\le n\,\E C_B\le n v_B\,\PP(C_B>0)\,.
\end{equation*}
If $F$ has $r$ free labels, the count vector of a uniform vertex in $F$ has an independent binomial contribution in each free label class. Each of these binomials has maximum point probability at most $1/2$. A block has at most $2p$ count vectors, so $v_*\le 2p\,2^{-r}|F|$.

Put $\lambda=1/(2nv_*)$. We have $v_*>0$ because a positive-dimensional subcube has active vertices. Since $I_B\le v_B$, the bound $e^x\le1+2x$ on $[0,1]$ gives
\begin{equation*}
 \E\!\left[\mathbf 1_{\{C_B=0\}}e^{\lambda I_B}\right]
 \le 1-\PP(C_B>0)+2\lambda\,\E I_B\le1\,.
\end{equation*}
Multiplying over independent blocks and applying Markov's inequality shows that the probability of closure with at least $|F|/8$ internal matching edges is at most $\exp(-2^r/(32np))$. If $F$ is closed and has fewer such edges, at most $|F|/4$ of its vertices are matched. At least half its vertices are active, by pairing the vertices along any free coordinate. Hence $|D\cap F|\ge |F|/4$. Both failure bounds sum to at most $e^{-n^2}$ over the at most $3^n$ subcubes, since $r\ge\eta p$ and $p\asymp\sqrt n$.
\end{proof}

\subsection{Analyzing the merging process}

\begin{proof}[Proof of \Cref{thm:two}]
Choose $\eta,k_0$ as in \Cref{lem:B}, increasing $k_0$ to at least~$4$, and suppose that the event in \Cref{lem:two-large} holds. Consider a subcube $F\in C_2\setminus C_1$. We will show that $|D\cap F|=\Omega(|F|)$, with the possible exception of some cubes. We already know this if $F$ has at least $\eta p$ free labels.

Let $U$ be the set of free labels of $F$, and suppose that $|U|<\eta p$. If an edge of the matching is contained in $F$, its lower vertex has hash in $U\cup(U-1)$ and its upper vertex has hash in $2U\cup(2U-1)$, where $2U=\{2u:u\in U\}$. Altogether there are at most $4|U|$ possibilities. If $\dim F\ge k_0$ then \Cref{lem:B} shows that at most a quarter of the vertices of $F$ are matched, since $F$ is closed. At least half are active, and so $|D\cap F|\ge |F|/4$.

Suppose next that $k=\dim F<k_0$. It suffices to find even one vertex in $D\cap F$. If $k=1$ then $F$ was formed by merging two points, at least one of which is active. Otherwise let $x$ be the bottom vertex of $F$, that is, the vertex of minimum Hamming weight.
\begin{itemize}
\item If $x\in V_2$ then $x$ is unmatched, since it can only be matched downwards.
\item If $x\in V_1$ then the $k$ vertices immediately above $x$ can only be matched to $x$.
\item If $x\in V_0$ then the next two levels of $F$ have sizes $k$ and $\binom k2$, and can only be matched to each other. These sizes are different unless $k=3$.
\end{itemize}

We are left with the case of a cube whose bottom vertex $x$ is in $V_0$ and whose middle two levels are matched perfectly. Let the three free coordinates have labels $a,b,c$. Summing the hashes of the vertices on each of the two middle levels, we see that
\begin{equation*}
 3h(x)+2(a+b+c)=2(3h(x)+a+b+c)+t\,,
\end{equation*}
where $t$ counts the matching edges using the second option in our construction. Hence $3h(x)=-t$. Since $0\le t\le 3$ and $p>3$, there are only four possible hashes for $x$. By \Cref{lem:A} there are $O(N/p)$ possibilities for $x$.

Each such cube costs us four parts, and different cubes in $C_2$ have different bottom vertices. All other new parts $F$ cost us at most $|F|=O(|D\cap F|)$ parts each. Since the parts are disjoint, \Cref{lem:two-deficit} gives
\begin{equation*}
 |C_1|-|C_2|=O(N/p+|D|)=O(N/\sqrt n)\,.
\end{equation*}
Since $|C_1|\ge 2N/3-O(1)$, the claimed lower bound follows. In particular $|C_2|>N/2$ for large $n$, and so $C_2$ contains a point and is tight.
\end{proof}

In particular, \Cref{thm:maximum-size} follows from \Cref{thm:two}.

\section{On the lower order term}\label{sec:barrier}

Can we improve the construction further? Suppose that we dispense with the hash function altogether, and allow an arbitrary matching between $V_1$ and $V_2$. We will show that even in this case, there is always a way of merging parts which loses us at least $\Omega(N/\sqrt n)$ parts compared to $2N/3$.

\begin{proof}[Proof of \Cref{thm:barrier}]
First merge pairs of adjacent points outside $V_0$ until no such pair remains. Let $D$ consist of the remaining points outside $V_0$, identifying points with their vertices. Since the edges still form a matching between $V_1$ and $V_2$, we have
\begin{equation*}
 |D|\ge \sum_{0\le 3r+1<n}\left|\binom n{3r+1}-\binom n{3r+2}\right|\,.
\end{equation*}
For $j=3r+1$ in the interval $[n/2-\sqrt n,n/2-\sqrt n/2]$, Stirling's formula gives
\begin{equation*}
 \binom n{j+1}-\binom nj=\frac{n-2j-1}{j+1}\binom nj
 =\Theta(1/\sqrt n)\cdot\Theta(N/\sqrt n)=\Theta(N/n)\,.
\end{equation*}
There are $\Theta(\sqrt n)$ such values of $j$, and so $|D|=\Omega(N/\sqrt n)$.

At this point we have $|V_0|+|D|$ points. We will get rid of all the points in $D$, together with an equal number of points in $V_0$.

Fix any coordinate $i$, and write $v^{\oplus i}$ for $v$ with coordinate $i$ flipped. For each $x\in D$, put $y=x^{\oplus i}$. If $y\in V_0$, merge the singleton parts $x,y$ into their edge. Otherwise $y$ belongs to an edge part $yz$, because $D$ has no adjacent pair. Let $w=z^{\oplus i}$. The vertices $x,y,z,w$ form a square. If $x$ has weight $1$ modulo three, $y$ is one level above $x$, $z$ is at the weight of $x$, and $w$ is one level below $x$. If $x$ has weight $2$ modulo three, $y$ is one level below $x$, $z$ is at the weight of $x$, and $w$ is one level above $x$. Thus $w\in V_0$ in both cases. The square consists of the edge part $yz$ and the two singleton parts $x,w$. Merge its three parts into the square.

These merges are disjoint. In the union of the edge parts just before these merges and the perfect matching in direction $i$, each chosen edge is a whole component, and each chosen square is the vertex set of a whole component with path $x,y,z,w$. Each of these chosen components contains exactly one vertex of $D$ and one of $V_0$. All the subcubes used in these merges are proper since $n\ge3$.

We are left with exactly $|V_0|-|D|$ points. Since each other part contains at least two vertices, the total number of parts is at most
\begin{equation*}
 |V_0|-|D|+\frac{N-|V_0|+|D|}{2}=\frac{N+|V_0|-|D|}{2}
 =\frac23N-\Omega(N/\sqrt n)\,.
\end{equation*}
We can now continue merging in an arbitrary way until we reach an irreducible subcube partition.
\end{proof}

\appendix
\section{Ordering the coordinates}\label{app:ordering}

In this appendix we complete the proof of \Cref{lb:main}. We first forget all about subcube partitions. Given several pairs $(i,B)$, when can we order the coordinates so that $i$ comes after some member of $B$ and before some other member of $B$, for all pairs simultaneously? We give a sufficient condition, and then use irreducibility to find $n-2$ pairs satisfying it.

\paragraph{Which scopes can we split simultaneously?}
For now consider arbitrary constraints $(i,B)$ on a finite set of labels, where $i\notin B$ and $|B|\ge2$. Each asks that $i$ lie between two members of $B$. Several constraints may have the same center. Write $D(i,B)=\{i\}\cup B$ as before. Given a family of constraints, let $c(X)$ count those with support contained in $X$. Call the family \emph{sparse} if
\begin{equation}\label{sparse}
                  c(X)\le |X|-2\qquad (|X|\ge2)\,.
\end{equation}
Call $X$ \emph{tight} for the family if $|X|\ge2$ and equality holds. Two tight sets meeting in at least two labels have tight union, since
\begin{equation*}
   c(X)+c(Y)\le c(X\cup Y)+c(X\cap Y)\le |X|+|Y|-4\,.
\end{equation*}
Thus distinct maximal tight sets meet in at most one label. Adding a constraint to a sparse family preserves sparsity exactly when no tight set contains its support.

\begin{lemma}[Simultaneous splitting]\label{split-order}
Every sparse family admits an order splitting all its constraints.
\end{lemma}
\begin{proof}
\emph{Reduction to triples.}
Remove a constraint $(i,B)$ with $|B|>2$ and fix $a\in B$. In the remaining family the pair $\{i,a\}$ lies in a unique maximal tight set $X$, since every pair is tight. Some $b\in B$ lies outside $X$, or the original constraint would have violated~\eqref{sparse} on $X$. We can therefore insert $(i,\{a,b\})$ while preserving sparsity. This stronger constraint suffices. Repeat until every support is a triple with a prescribed middle label.

\emph{Deleting a label.}
Induct on the number of labels, the empty family being immediate. Since there are at most $n-2$ triples on $n$ labels, some label $v$ lies in at most two triples. If it lies in at most one, delete it and its possible triple, apply induction, and insert $v$ in the required position. Any order of two labels extends to put a prescribed label in the middle of three.

Suppose $v$ occurs in two triples $A,B$. Remove $v$ and both triples. No tight set of the remaining family contains $U=(A\cup B)\setminus\{v\}$. Indeed, adjoining $v$ to such a set would add at least two constraints at the cost of one label, violating~\eqref{sparse}. We will add one constraint on three members of $U$ that permits reinsertion of $v$.

\emph{Three remaining labels.}
If $|U|=3$, the original triples share $v$ and one other label. Order this shared pair and insert each private label independently to satisfy its triple. On $U$ prescribe the middle label of the resulting order. This is allowed by the preceding paragraph. After induction the order on $U$ is the recorded one or its reverse, so we can insert $v$ in the corresponding gap.

\emph{Four remaining labels.}
If $|U|=4$, choose $a\in A\setminus\{v\}$ so that $v$ can be inserted immediately beside $a$ to satisfy $A$, whatever the order of the other two labels. Take the prescribed middle of $A$ if it differs from $v$, and either label otherwise. Choose $b\in B\setminus\{v\}$ in the same way.

Our candidate replacement triples are $A$ with $v$ replaced by $b$, and $B$ with $v$ replaced by $a$, retaining the middle position under the substitution. If both were forbidden, two tight sets would contain their supports. These supports meet in $\{a,b\}$ and cover $U$, so the tight union would contain $U$, a contradiction.

Use the first replacement if allowed, interchanging $A,B$ if necessary. After induction insert $v$ immediately beside $b$ on the side satisfying $B$. The order on $A$ now agrees with the replacement triple, so $A$ is satisfied too.
\end{proof}

\subsection{Selecting the scopes}\label{lb:counts}

By \Cref{split-order} it suffices to select $n-2$ scopes satisfying~\eqref{sparse}. We show that a maximal sparse selection always has this size. The key is to control the centers whose scopes are confined to maximal tight sets.

\begin{lemma}[Activity across a cut]\label{lb:connect}
Partition the coordinates into two nonempty sets $C,T$, optionally setting one coordinate $s$ aside first. Some $i\in C$ has a scope meeting $T$. Equivalently, the activities $A_i$ for $i\in C$ cannot all be written as a subcube on $T$ times a set on the remaining coordinates.
\end{lemma}
\begin{proof}
\emph{Reduction to a common face.}
Suppose the maximal subcube factor of every $A_i$ with $i\in C$ includes all of $T$. Write $F_i$ for its projection onto $T$, so $A_i=H_i\times F_i$. Choose an inclusion-maximal $F$ among the $F_i$ and put $C'=\{i\in C:F_i=F\}$. For $i\in C'$ and $j\in C\setminus C'$, choose $t\in F\setminus F_j$. On the slice $x_T=t$, every part leaves $j$ free. Flipping $j$ therefore stays in the same part and leaves its $i$-symbol unchanged. On this slice the part fixes $i$ exactly when the remaining bits other than $i$ belong to $H_i$. Thus $H_i$ is independent of $j$.

Keep $C'$ and move $C\setminus C'$ to $T$. For every retained coordinate the new subcube factor is $F$ extended freely over the moved coordinates. Relabel the sets $C,T$ and their common face $F$. In particular, any part fixing an $i\in C$ stays over $F$. At every point of that part the $i$-edge is active, so its base belongs to $A_i=H_i\times F$ and its $T$-coordinates belong to $F$.

\emph{Warm-up with no coordinate set aside.}
For $t\in F$, intersect the partition with $x_T=t$ to obtain a partition of $\Q^C$. This partition is the same for every $t\in F$. Indeed, the cell through $u\in\Q^C$ fixes exactly the coordinates $i$ with $u_{C\setminus\{i\}}\in H_i$, to their values in $u$. Call this common partition $\mathcal D$. It is nontrivial because each $H_i$ is nonempty. Hence every cell of $\mathcal D$ fixes some coordinate of $C$.

It follows that every part meeting $\Q^C\times F$ fixes a coordinate of $C$ and therefore stays over $F$. Thus $\Q^C\times F$ is a cubical union of whole parts. It contains at least two parts, since $\mathcal D$ is nontrivial. Irreducibility gives $F=\Q^T$. Now take any cell $R\in\mathcal D$. Every part meeting $R\times\Q^T$ projects onto $R$ on $C$, so this proper subcube is a union of whole parts. By irreducibility it is a single part. These parts cover the cube and all leave $T$ free, contradicting tightness.

\emph{Proof with one coordinate $s$ set aside.}
Fix $x_s=b$ and $x_T=t\in F$. As in the warm-up, the induced partition on $C$ is independent of $t$, but it can now depend on $b$. Call it $\mathcal D_b$. Let $D$ consist of the values $b$ for which $\mathcal D_b$ is nontrivial. Tightness on $C$ gives $D\ne\varnothing$.

In coordinate order $C,s,T$, consider $\Q^C\times D\times F$. It is exactly the union of the parts fixing some coordinate of $C$. Indeed, each point in this set lies in a nontrivial $C$-slice, so its part fixes such a coordinate. Conversely, at every point of a part fixing such a coordinate, the $T$-bits belong to $F$ and the cell in the $C$-slice is proper, so the $s$-bit belongs to $D$. Since $D$ is a nonempty subset of a one-bit cube, it is a subcube. Our union is therefore cubical and contains at least two parts. Irreducibility gives $F=\Q^T$ and $D=\Q$, so both $\mathcal D_0$ and $\mathcal D_1$ are nontrivial.

Take any cell $R$ occurring in either partition, and let $E_R=\{b:R\in\mathcal D_b\}$. Again $E_R$ is a nonempty subcube of one bit. A part meeting $R\times E_R\times\Q^T$ projects onto $R$ on $C$. In every $s$-slice that part meets, its $C$-projection is still $R$, so the corresponding $s$-bit belongs to $E_R$. Thus $R\times E_R\times\Q^T$ is a union of whole parts. It is proper because $R$ is proper, hence it is a single part. These parts cover the cube and all leave $T$ free, contradicting tightness.
\end{proof}

\paragraph{Scopes contained in a family of sets.}
Let $\mathcal L$ be a family of proper subsets of $[n]$, any two meeting in at most one coordinate. Say that $i$ is \emph{covered} if every scope of $i$ has its support in some member of $\mathcal L$, possibly a different member for each scope. For $X\in\mathcal L$ put
\begin{equation*}
 I_X=\{i\in X:\ i\text{ is covered and }D(i,B)\subseteq X
                      \text{ for some }B\in\mathcal B_i\}\,.
\end{equation*}

\begin{lemma}\label{lb:containment}
If $X\in\mathcal L$ and $|X|\ge2$, then $|I_X|\le |X|-2$.
\end{lemma}
\begin{proof}
For $u\in I_X$, draw arrows $u\to v$ to all members $v$ of all its scopes contained in $X$. Along any such arrow and for every $S$ disjoint from $X$ we have
\begin{equation}\label{monotone}
                       A_u|_S\subseteq A_v|_S\,.
\end{equation}
Indeed, starting at a point of $A_u$, vary only the scope containing $v$ to find a $v$-edge crossing its factor. Give the two ends the same $u$-bit. One part fixes $u$ and the other leaves it free, so the two points lie in different parts. The base of this $v$-edge belongs to $A_v$ and retains the original $S$-bits.

Suppose $|X\setminus I_X|\le1$. In the directed graph induced on $I_X$ every vertex has an outgoing arrow since a scope has at least two members. Take a strongly connected component $U$ with no arrow to another component of this induced graph. In particular $|U|\ge2$.

Every scope of every $u\in U$ lies in $X$. Otherwise a scope $S$ of $u$ has support in another $Y\in\mathcal L$, with $X\cap Y=\{u\}$. Thus $S$ misses $X$. By~\eqref{monotone} all $A_v$ for $v\in U$ have the same projection onto $S$, namely the indecomposable factor of $A_u$ on $S$. Projecting the factorization of $A_v$ shows that a single scope of $v$ contains $S$, since two nonempty intersections would split this factor. As $v$ is covered and $|S|\ge2$, the member of $\mathcal L$ containing this support must be $Y$. This would put all of $U$ in $X\cap Y$.

Hence all scopes at $U$ stay in $U\cup(X\setminus I_X)$. Setting aside the possible single coordinate in $X\setminus I_X$ contradicts \Cref{lb:connect}, since $X$ is proper.
\end{proof}

\begin{lemma}\label{selection}
There is a sparse family of $n-2$ scopes containing all the scopes of any one prescribed coordinate.
\end{lemma}
\begin{proof}
Start with all the scopes of the prescribed coordinate $i$. They form a sparse family, since any $k\ge1$ of their supports cover at least $1+2k\ge k+2$ labels. Add scopes while preserving sparsity until the family $\mathcal H$ is maximal.

Suppose $|\mathcal H|<n-2$. Its maximal tight sets form a family $\mathcal L$ of proper subsets meeting pairwise in at most one label. Every unselected scope has its support in one of these sets, by maximality of $\mathcal H$.

Write $I$ for the set of covered coordinates. Each $X\in\mathcal L$ contains the supports of exactly $|X|-2$ selected scopes, and these counts are disjoint. Each $i\notin I$ contributes a further selected scope, since some support at $i$ lies in no member of $\mathcal L$. \Cref{lb:containment} therefore gives
\begin{equation*}
 |\mathcal H|\ge n-|I|+\sum_{X\in\mathcal L}(|X|-2)
 \ge n-|I|+\sum_{X\in\mathcal L}|I_X|\ge n\,,
\end{equation*}
a contradiction. The last inequality holds since each covered coordinate has a scope and hence belongs to some $I_X$.
\end{proof}

\section{Another proof of the lower bound}\label{app:covariance}

In this appendix we give a different proof that every tight irreducible subcube partition $\scp$ of $\Q^n$, where $n\ge3$, has at least $2n-1$ parts. We use the notation of \Cref{lb:activities} and the factorization of $A_i$ described in \Cref{sec:factors}. We will also use \Cref{order,lb:containment}, neither of which requires the lower bound.

\subsection{Proof idea}

The space of real-valued functions on $\scp$ has dimension $|\scp|$, and so it suffices to come up with $2n-1$ linearly independent such functions. How can we construct functions on $\scp$? One way is to start with a function $f$ on $\Q^n$ and average it on each part $P\in\scp$.

It is natural to start with the $n+1$ functions $1,x_1,\ldots,x_n$. We will see that tightness guarantees that their averages are linearly independent. Where do we get $n-2$ more functions? It turns out that we can use quadratic monomials $x_i x_j$. In order to make this work, we will take our averages with respect to a suitably chosen product distribution.

The main observation is that after projecting away the contribution of the constant and linear functions, the inner product corresponding to $x_i x_j$ and $x_i x_k$ is proportional to the covariance of $x_j,x_k$ conditioned on $A_i$. For a generic choice of biases, we can tell whether this covariance vanishes just by looking at the factorization of $A_i$. This will allow us to reduce the problem to one about ordering the vertices of a graph.

\subsection{The covariance formula}\label{sec:covariance}

Let $\mu$ be the product distribution on $\Q^n$ with biases $p_1,\ldots,p_n\in(0,1)$, to be chosen later. For a function $f\colon\Q^n\to\mathbb R$, define $\hat f\colon\scp\to\mathbb R$ by
\begin{equation*}
 \hat f(P)=\E_{\mathbf x\sim\mu}[f(\mathbf x)\mid\mathbf x\in P]\,.
\end{equation*}
We endow the space of functions on $\scp$ with the inner product
\begin{equation*}
 \langle F,G\rangle=\sum_{P\in\scp}\mu(P)F(P)G(P)\,.
\end{equation*}
It will be convenient to work with the normalized variables
\begin{equation*}
 \chi_i(x)=\frac{x_i-p_i}{\sqrt{p_i(1-p_i)}}\,,\qquad \chi_{ij}=\chi_i\chi_j\quad(i\ne j)\,.
\end{equation*}
Thus $\E[\chi_i]=0$ and $\E[\chi_i^2]=1$. In conditional expectations we write $A_i$ for the event that the restriction of $\mathbf x$ to the coordinates other than $i$ belongs to $A_i$. Equivalently, the part containing $\mathbf x$ fixes $i$.

\begin{lemma}\label{lem:ip}
If $f,g$ depend on disjoint sets of coordinates then
\begin{equation*}
 \langle\hat f,\hat g\rangle=\E[fg]\,.
\end{equation*}
If in addition neither function depends on $i$ then
\begin{equation*}
 \langle\widehat{\chi_i f},\widehat{\chi_i g}\rangle
 =\mu(A_i)\E[fg\mid A_i]\,.
\end{equation*}
\end{lemma}
\begin{proof}
Since $P$ is a subcube, $\mu$ conditioned on $P$ is still a product distribution. Consequently $\hat f(P)\hat g(P)=\widehat{fg}(P)$. Averaging over $P$ gives the first formula.

For the second formula, if $i$ is free in $P$ then both $\widehat{\chi_i f}(P)$ and $\widehat{\chi_i g}(P)$ vanish. Otherwise $\chi_i$ is constant on $P$, and so their product is $\widehat{\chi_i^2fg}(P)$. Summing over the parts fixing $i$, we obtain
\begin{equation*}
 \langle\widehat{\chi_i f},\widehat{\chi_i g}\rangle
 =\E[\ind_{A_i}\chi_i^2fg]=\E[\chi_i^2]\E[\ind_{A_i}fg]=\mu(A_i)\E[fg\mid A_i]\,.\qedhere
\end{equation*}
\end{proof}

Taking $f=g=1$ in the second formula, we see that $\|\hat\chi_i\|^2=\mu(A_i)>0$ by tightness. The first formula shows that $\hat1,\hat\chi_1,\ldots,\hat\chi_n$ are pairwise orthogonal. This gives us our first $n+1$ linearly independent functions.

Let $\hat\chi_{ij}^{=2}$ be obtained from $\hat\chi_{ij}$ by subtracting its orthogonal projection onto the span of these $n+1$ functions.

\begin{lemma}[Covariance formula]\label{lem:covariance}
For distinct $i,j,k,\ell$ we have $\langle\hat\chi_{ij}^{=2},\hat\chi_{k\ell}^{=2}\rangle=0$. For distinct $i,j,k$ we have
\begin{equation*}
 \langle\hat\chi_{ij}^{=2},\hat\chi_{ik}^{=2}\rangle
 =\mu(A_i)\Cov(\chi_j,\chi_k\mid A_i)\,.
\end{equation*}
\end{lemma}
\begin{proof}
By \Cref{lem:ip}, $\hat\chi_{ij}$ is orthogonal to $\hat1$ and to every $\hat\chi_k$ with $k\notin\{i,j\}$. Applying the second formula in the same lemma gives
\begin{equation*}
 \hat\chi_{ij}^{=2}=\hat\chi_{ij}-\E[\chi_j\mid A_i]\hat\chi_i-\E[\chi_i\mid A_j]\hat\chi_j\,.
\end{equation*}
If the two pairs are disjoint then every term on one side is orthogonal to every term on the other side. If they intersect in $i$ then
\begin{align*}
 \langle\hat\chi_{ij}^{=2},\hat\chi_{ik}^{=2}\rangle
 &=\langle\hat\chi_{ij}^{=2},\hat\chi_{ik}\rangle\\
 &=\langle\hat\chi_{ij},\hat\chi_{ik}\rangle-\E[\chi_j\mid A_i]\langle\hat\chi_i,\hat\chi_{ik}\rangle\\
 &=\mu(A_i)\bigl(\E[\chi_j\chi_k\mid A_i]-\E[\chi_j\mid A_i]\E[\chi_k\mid A_i]\bigr)\,.\qedhere
\end{align*}
\end{proof}

\subsection{Choosing the biases}\label{sec:biases}

If $A_i$ factors as a Cartesian product separating $j$ from $k$ then conditioning on $A_i$ preserves the independence of $x_j,x_k$. Could the covariance vanish for some other reason? For the uniform distribution this can certainly happen. For example, any two bits of a uniformly random string of even parity on three bits are independent, even though the set of such strings is indecomposable.

\begin{lemma}\label{lem:cov-vanishing}
Choose $p_1,\ldots,p_n$ independently and uniformly in $(0,1)$. Almost surely, for all distinct $i,j,k$,
\begin{equation*}
 \Cov(\chi_j,\chi_k\mid A_i)\ne0
 \quad\Longleftrightarrow\quad
 \text{$j,k$ belong to the same scope of $i$}\,.
\end{equation*}
\end{lemma}
\begin{proof}
We have already proved one direction, since two coordinates not belonging to the same scope can be separated by a factorization of $A_i$. For the other direction we can replace $\chi_j,\chi_k$ by $x_j,x_k$, since this only rescales the covariance.

Write $r_t=p_t/(1-p_t)$ and consider the multilinear polynomial
\begin{equation*}
 P_i=\sum_{x\in A_i}\prod_{t\ne i}r_t^{x_t}\,.
\end{equation*}
Indeed, the probability of $x$ under the marginal of $\mu$ off $i$ is the corresponding monomial times $\prod_{t\ne i}(1-p_t)$. Writing $\partial_j$ for differentiation with respect to $r_j$, we get
\begin{equation*}
 \E[x_j\mid A_i]=\frac{r_j\partial_jP_i}{P_i}\,,\qquad
 \E[x_jx_k\mid A_i]=\frac{r_jr_k\partial_j\partial_kP_i}{P_i}\,.
\end{equation*}
Consequently the covariance vanishes exactly when
\begin{equation}\label{eq:P-deriv}
 P_i\partial_j\partial_kP_i=(\partial_jP_i)(\partial_kP_i)\,.
\end{equation}
Unless this is a polynomial identity, it holds with probability zero, since the odds have a joint density.

Suppose therefore that~\eqref{eq:P-deriv} is an identity. If $P_i$ doesn't depend on $r_j$ then $A_i$ fixes $j$ to zero, and we are done. Similarly we can assume that $P_i$ depends on $r_k$ as well as on $r_j$.

Factor $P_i$ into irreducible factors over $\mathbb R$. Since $P_i$ is multilinear, different factors involve disjoint sets of variables. Let $Q$ be the factor involving $r_j$. Since $\partial_jP_i$ is nonzero and independent of $r_j$, $Q$ cannot divide $\partial_jP_i$. By~\eqref{eq:P-deriv} it must therefore divide $\partial_kP_i$. The latter is nonzero and independent of $r_k$, and so $Q$ doesn't involve $r_k$.

Thus $P_i=QR$ with $j,k$ on different sides. Since the variables are disjoint, each monomial of $Q$ times each monomial of $R$ occurs in $P_i$ without cancellation. Taking supports gives a Cartesian factorization of $A_i$ separating $j,k$, assigning any missing variables the fixed value zero. This proves the claim for one triple, and there are only finitely many triples.
\end{proof}

\subsection{A graph on the factors}\label{sec:graph-criterion}

Fix biases satisfying \Cref{lem:cov-vanishing}. For each $i$, partition $[n]\setminus\{i\}$ into the scopes of $i$ and a singleton for each remaining coordinate. Form a graph $H$ with one vertex $(i,S)$ for each set $S$ in this partition, for each $i$. For every unordered pair $\{i,j\}$ of distinct coordinates, draw an edge between $(i,S)$ and $(j,T)$, where $j\in S$ and $i\in T$. Associate with this edge $e$ the function $f_e=\hat\chi_{ij}^{=2}$.

Notice that the degree of $(i,S)$ is $|S|$. In particular, the vertices of degree at least two correspond exactly to the scopes. Furthermore, for distinct edges $e,e'$ we have
\begin{equation*}
 \langle f_e,f_{e'}\rangle\ne0\quad\Longleftrightarrow\quad
 \text{$e,e'$ have a common endpoint}\,.
\end{equation*}
Indeed, by \Cref{lem:covariance,lem:cov-vanishing}, the pairs must share a coordinate $i$, and their other two coordinates must belong to the same scope of $i$.

\begin{lemma}\label{lem:matrix-rank}
Suppose we can order the vertices of $H$ so that $d$ of them have both an earlier neighbor and a later neighbor. Then $|\scp|\ge n+1+d$.
\end{lemma}
\begin{proof}
For each of these $d$ vertices $v$, choose an earlier neighbor $p(v)$ and a later neighbor $s(v)$. Consider the $d\times d$ matrix
\begin{equation*}
 M(u,v)=\langle f_{\{p(u),u\}},f_{\{v,s(v)\}}\rangle\,.
\end{equation*}
The diagonal entries are nonzero. If $u$ precedes $v$ then $p(u),u,v,s(v)$ appear in this order, so the two edges are disjoint and $M(u,v)=0$. Thus $M$ is triangular and nonsingular. In particular the $d$ functions $f_{\{p(u),u\}}$ are linearly independent, since any linear dependence would give the same dependence among the rows of $M$. They are all orthogonal to the $n+1$ functions we started with.
\end{proof}

At this point we could finish the proof using \Cref{selection,split-order}. Order the coordinates so as to split $n-2$ scopes, and replace each coordinate $i$ in the order by all vertices $(i,S)$ in an arbitrary order. Each split scope gives a vertex with neighbors on both sides. We give below the original argument, which avoids the simultaneous splitting lemma.

\subsection{Ordering the vertices}\label{sec:vertex-ordering}

How many vertices of a graph can we arrange to have neighbors on both sides? For a path we can do this for all vertices of degree at least two. For a cycle we necessarily lose two of them. The general answer follows from Gelbukh~\cite[Propositions~4 and~5]{gelbukh}. Indeed, orient each edge from its earlier endpoint to its later endpoint. The vertices without neighbors on both sides are precisely the sources and sinks. Conversely, any acyclic orientation is obtained in this way by taking a topological ordering. Gelbukh's propositions give the minimum number of sources and sinks in terms of the leaf blocks. We give the argument directly for orderings.

Recall that the blocks of a connected graph with at least one edge are its bridges and its maximal $2$-connected subgraphs. We call the latter blocks \emph{nontrivial}. The incidence graph between blocks and cutvertices is a tree, the \emph{block-cut tree}. Write $\mathcal L_c$ for the family of nontrivial blocks of $H$ containing exactly $c$ cutvertices of their connected component, and $d_2(H)$ for the number of vertices of degree at least two.

\begin{lemma}\label{lem:gelbukh}
The maximum number of vertices having neighbors on both sides in an ordering of $H$ is
\begin{equation*}
 d_2(H)-2|\mathcal L_0|-|\mathcal L_1|\,.
\end{equation*}
\end{lemma}
\begin{proof}
We can consider each connected component separately. An isolated vertex or a single edge contributes zero. For a $2$-connected component, the first and last vertices are lost, and \Cref{order} shows that we need lose no others.

In any other component, consider a nontrivial leaf block. At least one of its first and last vertices is not its unique cutvertex. All neighbors of this vertex belong to the block, so it is lost. These losses are distinct for different leaf blocks.

To see that this suffices, root the block-cut tree at a leaf block. In each block $B$ choose two distinct vertices $s(B),t(B)$ as follows.
\begin{itemize}
\item Choose $s(B)$ to be the parent cutvertex, or any vertex other than the cutvertex if $B$ is the root.
\item Choose $t(B)$ to be a child cutvertex if possible, and any vertex other than $s(B)$ otherwise.
\end{itemize}
Order each block from $s(B)$ to $t(B)$ using \Cref{order}, or the obvious order for a bridge. Visit the blocks in order of increasing distance from the root, concatenating their orders and omitting repeated occurrences of vertices. This preserves each block order, since the only vertex of a new block seen earlier is its first vertex.

Every cutvertex has an earlier neighbor in its parent block and a later neighbor in a child block. The only remaining losses are the first vertex of the root and the last vertex of every other leaf block. For a bridge this vertex has degree one, and for a nontrivial leaf block it accounts for the single loss allowed above.
\end{proof}

\subsection{Completing the proof}\label{sec:minimum-size-proof}

Put $\mathcal L=\mathcal L_0\cup\mathcal L_1$. Let $J$ consist of the vertices of degree at least two which are cutvertices or belong to no block in $\mathcal L$. A block $B\in\mathcal L_c$ contains $|B|-c$ vertices which are not cutvertices, where $|B|$ denotes its number of vertices. Consequently \Cref{lem:matrix-rank,lem:gelbukh} give
\begin{equation*}
 |\scp|\ge n+1+|J|+\sum_{B\in\mathcal L}(|B|-2)\,.
\end{equation*}

Every coordinate $i$ occurs at some vertex of degree at least two, since $A_i$ is not a subcube. If we had only one block in $\mathcal L$, we could therefore afford to lose two vertices. What if there are several such blocks?

For each $B\in\mathcal L$ form the set $X_B$ of coordinates $i$ such that $(i,S)\in B$ for some $S$. Start with these sets, keeping repetitions. Whenever two sets $X,Y$ intersect in at least two coordinates, replace them by their union. Since
\begin{equation*}
 (|X|-2)+(|Y|-2)=(|X\cup Y|-2)+(|X\cap Y|-2)\ge |X\cup Y|-2\,,
\end{equation*}
the resulting family $\mathcal X$ satisfies
\begin{equation*}
 \sum_{B\in\mathcal L}(|B|-2)\ge\sum_{X\in\mathcal X}(|X|-2)\,.
\end{equation*}
Here we used $|B|\ge|X_B|$. Each $X_B$ has at least three coordinates, since a vertex in $B$ has two neighbors in $B$ with distinct coordinates different from its own. If $[n]\in\mathcal X$ we are done.

Otherwise we can apply \Cref{lb:containment} to $\mathcal X$. Call a coordinate $i$ external if $(i,S)\in J$ for some $S$, and denote the set of external coordinates by $E$. Clearly $|J|\ge |E|$. If $i\notin E$ then for every scope $S$ of $i$, the vertex $(i,S)$ belongs to a block $B\in\mathcal L$ and is not a cutvertex. Consequently \emph{all} its neighbors belong to $B$, and so $\{i\}\cup S\subseteq X_B$. Thus $i$ is covered in the terminology of \Cref{app:ordering} and belongs to at least one of the sets $I_X$ defined there. We conclude that
\begin{equation*}
 |J|+\sum_{B\in\mathcal L}(|B|-2)
 \ge |E|+\sum_{X\in\mathcal X}(|X|-2)
 \ge |E|+\sum_{X\in\mathcal X}|I_X|
 \ge n\,.
\end{equation*}
In either case we have obtained the required lower bound $|\scp|\ge 2n-1$.

\section{AI usage}\label{sec:AI}

ChatGPT~6 conjectured the characterization in \Cref{thm:classification}. ChatGPT~6.2 proved it, and ChatGPT~6.3 simplified the proof. ChatGPT~6.2 also obtained the improved construction in \Cref{thm:maximum-size} and the obstruction in \Cref{thm:barrier}. More details on the development of these results appear in~\cite[Section~4]{main}. Codex prepared this draft from two versions of~\cite{main} and the accompanying notes.

\end{document}